\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Bounds for the Tur\'an Number of an Even Cycle},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\tr}{tr}
\title{Bounds for the Tur\'an Number of an Even Cycle}
\author{Samuel Korsky}
\date{December 14, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For every fixed $k\ge 7$, we construct $n$-vertex graphs with $\Omega_k(n^{1+3/(4k)})$ edges and no cycle of length $2k$. The construction allows certain shorter cycles, all of length divisible by four. In the other direction, we show that for $k\ge 17$ every $n$-vertex graph with no cycle of length $2k$ has at most $\frac12\sqrt{k-1}\,n^{1+1/k}+O_k(n)$ edges.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For $k\ge 2$, let $\ex(n,C_{2k})$ be the maximum number of edges in a simple graph on $n$ vertices with no cycle of length $2k$. A balanced complete bipartite graph has $\lfloor n^2/4\rfloor$ edges and no odd cycle. It contains every even cycle on at most $n$ vertices. How many edges must we give up to avoid just one even length?

In 1964, Erd\H{o}s~\cite[p.~33]{erdos} stated that $\ex(n,C_{2k})=O_k(n^{1+1/k})$. Bondy and \mbox{Simonovits}~\cite{bs} gave the first published proof in 1974. They showed that sufficiently many edges force a whole interval of even cycle lengths. In Remark~1 they conjectured that
\[
\ex(n,C_{2k})=\Theta_k(n^{1+1/k})
\]
for every $k$. The question remains open in general.

The girth conjecture of Erd\H{o}s asserts that $\Omega_k(n^{1+1/k})$ edges are possible even if we forbid \emph{all} cycles of length at most $2k$. Here the exponent has a simple explanation. Two distinct paths of length $k$ with the same ends would contain a cycle of length at most $2k$. Thus, in a graph of minimum degree $\delta$ and girth greater than $2k$, counting paths from one vertex gives $\delta(\delta-1)^{k-1}\le n-1$. Passing to a subgraph of minimum degree at least half the original average degree gives the upper bound in this case. Constructions from finite geometry attain the conjectured order for $k=2,3,5$. For the history of these problems see F\"uredi and Simonovits~\cite{fs}.

For general $k$, take each edge independently with probability $p=\alpha n^{-1+1/(2k-1)}$ and delete one edge from each cycle of length at most $2k$. The expected number of edges left is at least $\binom n2p-\sum_{j=3}^{2k}(np)^j$, which is $\Omega_k(n^{1+1/(2k-1)})$ for a sufficiently small constant $\alpha>0$.

In 1995, Lazebnik, Ustimenko and Woldar~\cite{luw} constructed graphs of girth greater than $2k$ giving the stronger lower bound $\Omega_k(n^{1+1/s})$, where $s=\lfloor(3k-2)/2\rfloor$. We improve the exponent for a single forbidden length.

\begin{theorem}\label{thm:lower}
Let $k\ge 7$ and put $d=2\lfloor k/2\rfloor+\lfloor k/3\rfloor$. For every power of two $q\ge 2$ there is a $q$-regular bipartite graph on $2q^d$ vertices containing no $C_{2k}$. In particular,
\[
\ex(n,C_{2k})\gg_k n^{1+1/d}\ge n^{1+3/(4k)}.
\]
\end{theorem}

We have $d<s$ for every $k\ge 7$. The gain comes from allowing certain shorter cycles. Every cycle of length at most $2k$ in our graph has length $4j$ for some integer $j$ with $k/3<j<k/2$. Each integer $j$ in this interval saves one field element in the description of a vertex. Since
\[
\frac1s=\frac{2}{3k}+O(k^{-2})\qquad\text{and}\qquad \frac1d=\frac{3}{4k}+O(k^{-2}),
\]
this closes a quarter of the gap between $1/s$ and $1/k$ to first order in $1/k$.

A second question is how the constant in the upper bound depends on $k$. Write
\[
\gamma_k=\limsup_{n\to\infty}\frac{\ex(n,C_{2k})}{n^{1+1/k}}.
\]
Lemma~2 of Bondy and Simonovits~\cite{bs} gives $\gamma_k\le 20k$. Verstra\"ete~\cite{verstraete} obtained $\gamma_k\le 8(k-1)$ and Pikhurko~\cite{pikhurko} obtained $\gamma_k\le k-1$. The first sublinear bound was due to Bukh and Jiang~\cite{bj}, whose corrected proof gives $\gamma_k\le 80\sqrt{k}\log k$. Zhiyang He~\cite{he} improved this to $16\sqrt{5k\log k}$. Recently, Wu and Peng~\cite{wp} announced the bound $\gamma_k\le (1/\sqrt{2}+o(1))\sqrt{k}$ as $k\to\infty$.

\begin{theorem}\label{thm:upper}
For every fixed integer $k\ge 17$,
\[
\ex(n,C_{2k})\le \frac{\sqrt{k-1}}2\,n^{1+1/k}+O_k(n).
\]
\end{theorem}

In particular, $\gamma_k/\sqrt{k}\le\frac12\sqrt{1-1/k}<\frac12$. When only $C_{2k}$ is forbidden, two paths of length $k$ with the same ends may share internal vertices. We count shortest paths backwards. Motivated by the abstract of Wu and Peng~\cite{wp}, we bound the number of ways to go back two layers in a breadth-first search. With few exceptions there are at most four choices for the last step or at most $k-1$ for the last two steps together. Since $4\le\sqrt{k-1}$, induction gives at most $(k-1)^{k/2}$ paths of length $k$ between fixed ends that avoid the exceptional steps. We count walks using an exceptional step separately.

\section{Proof of the lower bound}
\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Put $r=\lfloor k/2\rfloor$ and $c=\lfloor k/3\rfloor$, so $d=2r+c$. We represent a cycle of length $2\ell$ by a polynomial matrix whose trace has degree $\ell$. A determinant identity will recover this trace through degree $k$ from the matrix entries through degree $r$.

Let $G$ be the group of $2\times 2$ matrices of determinant one over $\F_q[t]/(t^{r+1})$ equal to $I$ at $t=0$. Then $|G|=q^{3r}$. The first three entries are free apart from their constant terms, and the upper left entry is a unit, so the determinant determines the fourth.

Let $H$ consist of the matrices
\[
(1+u)I+\beta t^r E_{12},\qquad u=\sum_{k/3<j<k/2}u_jt^j,
\]
where $E_{12}$ has a one in the upper right corner and zeros elsewhere. The coefficients may be chosen freely in $\F_q$, except that $\beta=0$ when $k$ is odd.

Write two such matrices as $I+X$ and $I+Y$. Since $2(c+1)>r$, we have $XY=0$ in the ring, so multiplication adds the coefficients. Also $(1+u)^2=1+u^2=1$ in characteristic two. Thus $H$ is a subgroup of $G$. It is central since $t^rE_{12}$ commutes with every matrix congruent to $I$ modulo $t$. The free coefficients are $u_{c+1},\ldots,u_r$ with $u_r$ replaced by $\beta$ for even $k$. Hence $|H|=q^{r-c}$.

Our points are the $q^{3r}/q^{r-c}=q^d$ elements of $G/H$. For $y\in\F_q$ put
\[
N_y=\binom{1}{y}\begin{pmatrix}y&1\end{pmatrix}.
\]
The lines of direction $y$ are the orbits on $G/H$ of right multiplication by $I+btN_y$ as $b$ ranges over $\F_q$. Since $N_y$ has trace and determinant zero and $N_y^2=0$, these matrices have determinant one and their parameters add. Only $b=0$ gives an element of $H$, as we see from the coefficient of $t$. Thus every line has $q$ points and every point lies on one line of each direction. Counting lines of different directions separately, the incidence graph has $q^d$ vertices in each part and $q^{d+1}$ edges.

Suppose there is a cycle of length $2\ell\le 2k$. Starting at a point and going round the cycle, let $y_i$ be the direction of the $i$th line and $b_i$ the parameter taking us from one point to the next. Then $b_i\ne 0$ and $y_i\ne y_{i+1}$, where $y_{\ell+1}=y_1$. Form the product
\[
W=\prod_{i=1}^{\ell}(I+b_itN_{y_i})
\]
over the polynomial ring $\F_q[t]$, before reducing modulo $t^{r+1}$. In the product of the $N_{y_i}$, each row times the next column gives $y_i+y_{i+1}$. The trace pairs the last row with the first column. Thus
\[
[t^\ell]\tr W=\left(\prod_{i=1}^{\ell}b_i\right)\tr(N_{y_1}\cdots N_{y_\ell})=\prod_{i=1}^{\ell}b_i(y_i+y_{i+1})\ne 0.
\]

On the other hand, the cycle returns to its starting point, so $W$ reduces to an element of $H$. Write $z=1+u$ for its diagonal entry, taking $u$ as a polynomial. Every entry of $W-zI$ is divisible by $t^{r+1}$, with the possible exception of the upper right entry when $k$ is even, which is divisible by $t^r$. Hence $t^{k+1}$ divides $\det(W-zI)$. Since $\det W=1$ even before reduction,
\[
0\equiv\det(W-zI)=1+z\tr W+z^2=u^2+(1+u)\tr W\pmod{t^{k+1}}.
\]
Here $u^3$ is divisible by $t^{k+1}$, so $\tr W\equiv u^2\pmod{t^{k+1}}$. But $u^2=\sum_{k/3<j<k/2}u_j^2t^{2j}$. Comparing the nonzero coefficient of $t^\ell$ shows that $\ell=2j$ for some $k/3<j<k/2$. In particular $\ell\ne k$.

For large $n$, take the largest power of two $q$ with $2q^d\le n$ and add isolated vertices. Then $q>\frac12(n/2)^{1/d}$, giving the asserted bound since $d\le 4k/3$.
\end{proof}

\section{Proof of the upper bound}
\label{sec:upper}

Fix $k\ge 17$ and let $G$ be a $C_{2k}$-free graph of maximum degree $\Delta$. Let $V_i$ be the set of vertices at distance $i$ from a fixed root. For $v\in V_i$ with $i\ge 1$, its \emph{parents} are the vertices in $P(v)=N(v)\cap V_{i-1}$. Put $p(v)=|P(v)|$ and set $p(v)=0$ at the root.

Call a step from $V_{i-1}$ to $v\in V_i$ \emph{good} if
\begin{equation}\label{eq:good}
p(v)\le 4\qquad\text{or}\qquad \sum_{b\in P(v)}p(b)\le k-1.
\end{equation}
All other steps are bad. The sum in~\eqref{eq:good} counts the ways to go back two layers from $v$. We will show that only $O_k(\Delta^i)$ bad steps start in $V_i$ for $0\le i<k$.

We use the following observation twice. Let $A\subseteq V_i$, $1\le i<k$, and take a family of subsets of $A$ of sizes $2$ to $k^2$, each occurring $O_k(1)$ times. Join points which share a set. Repeatedly delete a point with fewer than $10k^3$ neighbours and all sets containing it. Each deletion removes only $O_k(1)$ sets, all in the current closed neighbourhood of the point. To bound the family by $O_k(|A|)$ it suffices to rule out a nonempty remainder.

If any sets remain, take a component of the resulting auxiliary graph. In a breadth-first tree let $w\in V_a$ be the last common ancestor of its points. Colour each point by the child of $w$ on the path to it. At least two colours occur. Put $R=k-i+a$, so $k-i\le R\le k-1$.

A path in $G$ of length $2R$ joining two points of this component and avoiding all earlier layers must have ends of the same colour. Otherwise the tree path between its ends has length $2(i-a)$ and lies internally in earlier layers, completing a $C_{2k}$. Thus it suffices to show that every remaining set is monochromatic.

\begin{lemma}\label{lem:one}
Let $A\subseteq V_i$ with $0\le i<k$ and let $B$ be a subset of $V_i$ or $V_{i+1}$ disjoint from $A$. Put $S_b=N(b)\cap A$ for $b\in B$. For all but $O_k(|A|)$ edges $ab$ between $A$ and $B$, either $|S_b|\le 2$ or $S_b$ occurs at least $k$ times in $B$. In the latter case $|S_b|<k$.
\end{lemma}

\begin{proof}
A set of size at least $k$ occurring $k$ times would give a $K_{k,k}$ and hence a $C_{2k}$. Assume $i\ge 1$. For each $S_b$ of size at least three occurring fewer than $k$ times, keep it whole if $|S_b|<k$. Otherwise split it into disjoint $k$-sets, dropping a remainder of size less than $k$. We keep at least half the points of each such $S_b$. Retain the label $b$ on each set. Again no $k$-set occurs $k$ times.

Apply the observation above. Take distinct $x,y$ in a remaining set labelled $b$. If $R=1$, the path $xby$ gives them the same colour. Otherwise take a third point $z$ in this set. From $z$ make $R-1$ moves, each joining two points in a remaining set via its label in $B$. Avoid $x,y,b$ and all visited vertices. At each move at most $k$ labels and $2k$ points are forbidden. Each forbidden label rules out at most $k$ neighbours of the current point since its sets are disjoint. Thus there is always a choice.

Prepend $xbz$ or $ybz$. The two paths of length $2R$ end at the same point, so $x,y$ have the same colour. Every set is monochromatic, a contradiction.
\end{proof}

In particular, $e(A,B)=O_k(|A|+|B|)$ under the hypotheses of Lemma~\ref{lem:one}. We also have $e(G[V_i])=O_k(|V_i|)$ for $i<k$, since a random bipartition of $V_i$ puts half its edges across the cut in expectation.

\begin{lemma}\label{lem:two}
Let $A=V_i$, $B=V_{i+1}$ and $C=V_{i+2}$, where $0\le i\le k-2$. The number of bad steps from $B$ to $C$ is $O_k(|B|+\Delta|A|)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:one}, apart from $O_k(|B|)$ exceptions, every bad step from $B$ to $C$ ends at a vertex $v$ whose parent set occurs at least $k$ times and satisfies
\[
5\le p(v)<k,\qquad \sum_{b\in P(v)}p(b)\ge k.
\]
For $i=0$ this is impossible. Each such $v$ accounts for fewer than $k$ steps. By the same lemma only $O_k(|A|)$ vertices of $B$ have at least $k$ parents, so we may discard their $O_k(\Delta|A|)$ children.

From the remaining candidates choose a maximal collection with disjoint parent sets. Each choice excludes at most $k\Delta$ candidates, so it suffices to bound the collection by $O_k(|A|)$.

For each chosen $v$ write $P(v)=\{b_1,\ldots,b_h\}$, $S_j=P(b_j)$ and $U=\bigcup_{j=1}^h S_j$. Then
\[
5\le h<k,\qquad \sum_{j=1}^h|S_j|\ge k,\qquad 2\le |U|\le k^2.
\]
Since $P(v)$ occurs at least $k$ times, reserve $h-1$ vertices of $C$ with exactly these parents. The vertices of $B$ and $C$ used for different choices are disjoint.

Call a pair of distinct points $x,y\in U$ \emph{flexible} if $x\in S_j$ and $y\in S_{j'}$ for some $j\ne j'$. For any $2\le m\le h$ we can join such a pair by a path of length $2m$. Visit $m$ distinct parents, starting at $b_j$ and ending at $b_{j'}$, and use a different reserved vertex between each two successive parents. Every other pair can be joined by a path of length two through a common neighbour in $B$. All these paths meet $A$ only at their ends.

The flexible pairs connect $U$. If $x,y$ do not form a flexible pair, both belong solely to the same $S_j$ and each forms a flexible pair with any point of another $S_{j'}$.

We claim that each $U$ occurs $O_k(1)$ times. Since $|U|\le k^2$, there are only $O_k(1)$ lists $(S_1,\ldots,S_h)$ on $U$. Suppose one occurs at least $|U|$ times. Order $U$ starting with a flexible pair. For each initial segment of at least two points, join them cyclically using a separate copy of the list for each connection. For two points we use two copies, one in each direction. The paths have disjoint interiors, so this gives a simple cycle.

For a flexible pair we can choose any half-length from $2$ to $h$, and for any other pair we use $1$. The possible half-lengths of the cycle form an integer interval of width at least $h-2\ge 3$ since the first pair stays consecutive. Its minimum starts at $4$ and increases by at most $3$ per insertion, as one connection is replaced by two. The final maximum is at least $\sum_j|S_j|\ge k$. Indeed, each point contributes at least $1$ through its outgoing connection, and a point in several sets can contribute $h$ since that connection is flexible. Thus the intervals overlap and one contains $k$, giving a $C_{2k}$.

We may now apply the observation preceding Lemma~\ref{lem:one} to the family of sets $U$. Suppose some sets remain. Since $i\le k-2$ we have $R\ge 2$. If $R\le 5$, each flexible pair can be joined by a path of length $2R$ and so has ends of the same colour. By connectivity each $U$ is monochromatic.

Suppose $R>5$ and fix a remaining $U$. Since every point has at least $10k^3$ neighbours and $|U|\le k^2$, some other remaining set $U'$ meets $U$ and contains a point outside $U$. The flexible pairs in $U'$ connect it, so one of them, say $yz$, has $y\in U$ and $z\notin U$.

Fix $x\in U\setminus\{y\}$. We will build two paths with a common end, starting at $x$ and $y$ respectively. The path from $x$ first goes to $y$ through the member corresponding to $U$. This takes $2b$ edges, where $b=1$ or $2$. We can make up this difference by varying the length of the path from $y$ to $z$.

Build the common part first. Starting at $z$, repeatedly move to a new point through an unused member of the collection, taking two or four edges at each move. Avoid $x,y$ and the members corresponding to $U,U'$. Stop as soon as the length $2L$ reaches $2(R-5)$. This is always possible, since fewer than $2k$ members have been used, each rules out at most $k^2$ neighbours, and fewer than $2k$ points must be avoided.

Since the last move adds one or two to $L$, we have $R-L\in\{4,5\}$. We can therefore prepend to this last path either a path from $y$ to $z$ of length $2(R-L)$, or the path from $x$ to $y$ followed by a path from $y$ to $z$ of length $2(R-L-b)$. Both lengths required for $yz$ are available in $U'$ since $2\le R-L-b<R-L\le 5$. The two resulting paths have length $2R$ and the same end, so $x$ and $y$ have the same colour. Thus every $U$ is monochromatic, again a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Put $K=k-1$. Fix any root in a $C_{2k}$-free graph on $N$ vertices. For $0\le j\le k$, the number of walks from the root to any fixed point of $V_j$ using only good steps is at most $K^{j/2}$. We argue by induction on $j$, starting with the trivial walk for $j=0$. If the last vertex has at most four parents, there are at most $4K^{(j-1)/2}\le K^{j/2}$ such walks since $K\ge 16$. Otherwise~\eqref{eq:good} gives at most $K$ choices for the last two steps together, and the bound follows from $K\cdot K^{(j-2)/2}=K^{j/2}$.

Now consider the first bad step of a walk of length $k$, say from $V_i$. There are $O_k(\Delta^i)$ possibilities for this directed edge. Indeed, $|V_j|\le\Delta^j$, so Lemma~\ref{lem:one} and the cut argument following it handle steps backwards or within $V_i$. Lemma~\ref{lem:two} handles steps to $V_{i+1}$ when $i\ge 1$, and all steps from the root are good. Each such edge can be preceded by at most $K^{i/2}$ good walks and followed by at most $\Delta^{k-i-1}$ walks. Hence the number of walks from the root with a bad step is at most
\[
\sum_{i=0}^{k-1} K^{i/2}\cdot O_k(\Delta^i)\cdot\Delta^{k-i-1}=O_k(\Delta^{k-1}).
\]

Let $M$ be the adjacency matrix and $\bar d$ the average degree. The row sum of $M^k$ at a vertex counts the walks of length $k$ from that vertex. Taking each vertex in turn as the root gives
\begin{equation}\label{eq:walks}
\bar d^k\le\lambda_{\max}(M)^k\le\max_x\sum_y(M^k)_{xy}\le NK^{k/2}+O_k(\Delta^{k-1}).
\end{equation}
The first inequality follows by applying the Rayleigh quotient to the all-ones vector. For the second, take a coordinate of largest absolute value in an eigenvector for $\lambda_{\max}(M)$ and use the triangle inequality in that row of $M^k$.

To use~\eqref{eq:walks} we need the error term to be small compared with $n$. We will achieve this by bounding $\Delta$ in a subgraph of large minimum degree.

Starting with the given $n$-vertex graph, repeatedly delete a vertex of current degree less than $n^{1/k}$. Suppose $N>0$ vertices remain, with minimum, average and maximum degrees $\delta,\bar d,\Delta$, respectively. Root a breadth-first tree at a vertex of degree $\Delta$. By Lemma~\ref{lem:one} and the cut argument, for some constant $D$ depending only on $k$ and every $1\le i<k$,
\[
\delta|V_i|\le D\bigl(|V_{i-1}|+|V_i|+|V_{i+1}|\bigr).
\]
For large $n$ we have $\delta\ge n^{1/k}\ge 4D$. Starting with $|V_1|=\Delta\ge |V_0|$, induction gives $|V_{i+1}|\ge \delta|V_i|/(2D)$ for $1\le i<k$. Consequently
\[
n\ge |V_k|\ge \Delta\left(\frac{\delta}{2D}\right)^{k-1},
\]
so $\Delta=O_k(n^{1/k})$.

Applying~\eqref{eq:walks} to the remaining graph gives $\bar d^k\le K^{k/2}n+O_k(n^{1-1/k})$, and hence $\bar d\le\sqrt K\,n^{1/k}+O_k(1)$. As each deletion cost at most $n^{1/k}$ edges and $\sqrt K/2\ge 1$, the original graph has at most
\[
(n-N)n^{1/k}+\frac{N}{2}\left(\sqrt K\,n^{1/k}+O_k(1)\right)\le \frac{\sqrt{k-1}}2\,n^{1+1/k}+O_k(n)
\]
edges. This also holds if every vertex was deleted.
\end{proof}

\end{document}